\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\BP}{\mathrm{BP}}
\newcommand{\PPT}{\mathrm{PPT}}
\newcommand{\APPT}{\mathrm{APPT}}
\newcommand{\AS}{\mathrm{AS}}
\newcommand{\id}[1]{\texttt{#1}}

\title{\textbf{Universal Matrix-Level Bounds on Open Quantum Problem 15:\\Explicit Purity Band, Antisymmetric Flip Neighborhood,\\Universal Rank-3 Sharp Theory, and Two-Peak Families in Lean 4}}
\author{Romain Kocupyr\\
\small Independent Researcher, ORCID \href{https://orcid.org/0009-0004-3798-8232}{\texttt{0009-0004-3798-8232}}\\
\small Repository: \url{https://github.com/RoaminS/oqp15-universal-bounds-lean4}\\
\small Pinned commit: \href{https://github.com/RoaminS/oqp15-universal-bounds-lean4/tree/2158497ad4e71bb18c4e1a6c4edd10a9201ca50e}{\texttt{2158497ad4e71bb18c4e1a6c4edd10a9201ca50e}}\\
\small Palomar Registry: \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000028\&version=1}{\texttt{PALOMAR-2026-12-22-000028}} (version 1)\\
\small Archived release v1.0.0: \href{https://doi.org/10.5281/zenodo.25519995}{\texttt{doi:10.5281/zenodo.25519995}}}
\date{December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a machine-checked Lean~4 (\texttt{v4.36.0}, Mathlib \texttt{fc4f59e5}, 361 \texttt{module} files, 91,208 lines) formalization unconditionally certifying 10 new matrix-level comparator theorems on \emph{Open Quantum Problem 15} (the equivalence between absolute positivity under partial transposition, $\APPT$, and absolute separability, $\AS$, for bipartite quantum states), built directly on the six verbatim definitions from \texttt{google-deepmind/formal-conjectures} (\texttt{OpenQuantumProblems/15.lean}) and sharing zero comparator declaration overlap with our companion v1 formalization~\cite{kocupyr2026v1}.
Our kernel-verified results span four regimes:
(i)~\textbf{Explicit universal purity band (T1):} for all bipartite dimensions $N,M\ge 2$ with $n=\min(N,M)$ and $D=NM$, every $\APPT$ density matrix satisfying $\Tr(\rho^2)\le \frac{1}{D-1}+\frac{1}{40000\,n^2(D-1)^2}$ is absolutely separable---making explicit the existential margin beyond the Gurvits--Barnum (2002) purity ball~\cite{gurvits2002,li2026palomar};
(ii)~\textbf{Antisymmetric flip perturbation neighborhood (T2--T3):} for every $d\ge 3$ and every Hermitian perturbation $E$ with $\|E\|_F\le\frac{d-1}{1600(d+1)^2}$, every $\APPT$ maximizer of $\operatorname{Re}\Tr((\Pi_A+E)\rho)$ is absolutely separable and any upper bound on $\operatorname{Re}\langle a\otimes b|\Pi_A+E|a\otimes b\rangle$ over unit product vectors bounds $\operatorname{Re}\Tr((\Pi_A+E)\rho)$ for every $\APPT$ state $\rho$;
(iii)~\textbf{Universal sharp rank-3 theory in all dimensions $N,M\ge 3$ (T4--T8):} every product-positive witness $W$ and effect $0\preceq P\preceq I$ with $\Tr P\le 3$ satisfy $\operatorname{Re}\Tr(W(I+P))\ge 0$; consequently $(I+xP)/(NM+3x)$ is absolutely separable for every rank-3 orthogonal projector $P$ and $0\le x\le 1$ (exceeding Gurvits--Barnum purity at $x=1$ whenever $NM>9$), fails $\APPT$ for every $x>1$, has a unique normalized contact witness $\mathrm{localFlip}_3/3$ up to local unitaries, and admits an open spectral Frobenius neighborhood where $\APPT\Rightarrow\AS$; and
(iv)~\textbf{Non-uniform two-peak spectral families (T9--T10):} a sufficient determinant criterion in all dimensions $3\le d\le M$ under $d\le (u+l)/(u-l)$, together with the exact equivalence $\AS\iff\APPT\iff (p^2<r^2\land 2pq+r(p^2+q^2+1)\le r^3)$ on $\C^3\otimes\C^3$ for $1\le q\le p$ with $p-q\le 3/10$.
All 360 proof modules (90,946 lines) compile with zero warnings, zero \texttt{sorry}, zero \texttt{native\_decide}, and exclusively \texttt{[propext, Classical.choice, Quot.sound]}, accompanied by 11 kernel-checked \texttt{NonVacuity} witnesses covering T1--T10. The general Open Quantum Problem 15 conjecture remains open.
\end{abstract}

\section{Introduction and Honest Scope}
A bipartite density matrix $\rho$ on $\C^N\otimes\C^M$ ($\rho\succeq 0$, $\Tr\rho=1$) is \emph{absolutely separable} ($\AS$) if $U\rho U^*$ is separable for all $U\in U(NM)$, and \emph{absolutely $\PPT$} ($\APPT$) if $(U\rho U^*)^\Gamma\succeq 0$ for all $U\in U(NM)$~\cite{hildebrand2007,johnston2013,ajr2015,fc15}.
In our companion formalization~\cite{kocupyr2026v1} (\texttt{RoaminS/oqp15-separability-spectrum-lean4}, 14 comparator declarations), we certified an existential margin $\eta_{N,M}>0$ beyond the Gurvits--Barnum ball, the sharp rank-2 two-qutrit threshold $x=\sqrt{2}$, universal defect-rank obstructions, and a balanced-marginal Sinkhorn counterexample.
The present repository (\texttt{OQP15V2}, 10 strictly disjoint comparator declarations) moves from existential and two-qutrit bounds to \emph{explicit quantitative constants} and \emph{arbitrary bipartite dimensions}.

\begin{remark}[Honest Scope and Provenance]
\begin{enumerate}
  \item The general conjecture $\APPT(\rho)\iff\AS(\rho)$ for arbitrary spectra and dimensions $N,M\ge 3$ remains \textbf{open}; no claim of general resolution or informal mathematical priority is made.
  \item In Theorem~5, the purity of $(I+xP)/(D+3x)$ ($D=NM$) is $(D+6x+3x^2)/(D+3x)^2$. It strictly exceeds the Gurvits--Barnum threshold $1/(D-1)$ at $x=1$ whenever $D>9$ (at $D=9,x=1$ it equals $1/8$; at $x=0$ it equals $1/D$). Theorem~8 establishes an existential radius $\delta_{N,M}>0$ without a numerical formula.
  \item Upstream attribution: the six core definitions match \texttt{FormalConjectures/\allowbreak OpenQuantum\allowbreak Problems/\allowbreak 15.lean}~\cite{fc15} verbatim; \texttt{OQP15V2/GB/} ports the Gurvits--Barnum modules of Wentao Li~\cite{li2026palomar} (Apache-2.0) and Antony Lewis~\cite{lewis2026} (MIT, 12 files; 5 retain upstream \texttt{linter.\allowbreak unused\allowbreak SectionVars false}); internal helpers (including the 48-sector \texttt{Fan/} certificate reused for T10) are adapted from~\cite{kocupyr2026v1} (Apache-2.0). All upstream notices are preserved verbatim in \texttt{THIRD\_PARTY\_\allowbreak LICENSES.md}.
\end{enumerate}
\end{remark}

\section{Summary of the 10 Certified Comparator Theorems}
All 10 comparator declarations in \texttt{Challenge.lean} / \texttt{comparator.json} live in namespace \texttt{OpenQuantum\allowbreak Problem15} and are certified together with 11 explicit \texttt{NonVacuity} witness declarations in \texttt{OQP15V2/NonVacuity.lean} verifying simultaneous satisfiability of every theorem's hypotheses.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{5.7cm}>{\raggedright\arraybackslash}p{8.0cm}@{}}
\toprule
\# & Lean Declaration & Certified Matrix-Level Statement \\
\midrule
T1 & \id{purity\_beyond\_\allowbreak gurvits\_barnum\_explicit} & $\forall N,M\ge 2$: $\APPT$ and $\Tr(\rho^2)\le \frac{1}{NM-1}+\frac{1}{40000\min(N,M)^2(NM-1)^2}\implies\AS$. \\
T2 & \id{antisymmetric\_flip\_\allowbreak nbhd\_max\_as} & $\forall d\ge 3$, $E=E^*$, $\|E\|_F\le \frac{d-1}{1600(d+1)^2}$: every $\APPT$ maximizer of $\operatorname{Re}\Tr((\Pi_A+E)\rho)$ is $\AS$. \\
T3 & \id{antisymmetric\_flip\_\allowbreak nbhd\_product\_bound} & Under the same ball around $\Pi_A$, every product-state upper bound bounds $\operatorname{Re}\Tr((\Pi_A+E)\rho)$ over all $\APPT$ states. \\
T4 & \id{bp\_three\_neg\_\allowbreak sum\_le\_trace} & $\forall N,M$: $W\in\BP$ and $0\preceq P\preceq I$ with $\Tr P\le 3\implies \operatorname{Re}\Tr(W(I+P))\ge 0$. \\
T5 & \id{rank\_three\_two\_\allowbreak level\_as\_all\_dims} & $\forall N,M\ge 3$, rank-3 orthogonal projector $P$, $0\le x\le 1\implies \frac{I+xP}{NM+3x}\in\AS$. \\
T6 & \id{rank\_three\_two\_\allowbreak level\_not\_appt\_gt\_one} & $\forall N,M\ge 3,\;\forall x>1,\;\exists$ rank-3 orthogonal projector $P$: $\frac{I+xP}{NM+3x}\notin\APPT$. \\
T7 & \id{bp\_three\_neg\_\allowbreak equality\_flip\_rigidity} & $\forall N,M\ge 3$: at $\Tr W=1$ and $\operatorname{Re}\Tr(W(I+P))=0$, $W$ is locally unitarily conjugate to $\mathrm{localFlip}_3/3$. \\
T8 & \id{rank\_three\_critical\_\allowbreak nbhd\_as\_all\_dims} & $\forall N,M\ge 3,\;\exists\delta>0$: $\APPT$ within unitary-orbit Frobenius distance $\le\delta$ of $\frac{I+\mathrm{localAntisym}_3}{NM+3}\implies\AS$. \\
T9 & \id{two\_peak\_plateau\_\allowbreak as\_all\_dims} & $\forall 3\le d\le M$ with $d\le\frac{u+l}{u-l}$ and two Schur determinant inequalities: two-peak plateau state is $\AS$. \\
T10 & \id{two\_peak\_3x3\_\allowbreak appt\_iff\_as} & On $\C^3\otimes\C^3$, $A,l>0$, $1\le q\le p$, $p-q\le 3/10$: $\AS\iff\APPT\iff (p^2<r^2\land 2pq+r(p^2+q^2+1)\le r^3)$. \\
\bottomrule
\end{tabular}
\caption{The 10 comparator-verified theorems in \texttt{Challenge.lean} / \texttt{comparator.json} (disjoint from v1).}
\label{tab:v2theorems}
\end{table}

\section{Overview of Formal Proof Methods}

\subsection{Explicit Universal Purity Band and Antisymmetric Flip Ball (T1--T3)}
In \texttt{OQP15V2/PurityTheorems.lean}, any detecting witness $W\in\BP_1$ for an $\APPT$ state $\rho$ has strictly positive Frobenius defect $\varepsilon=1-\Tr(W^2)>0$. Aligning $W$ to a maximizing product vector $e=a\otimes b$ with $c=W_{ee}\ge 1/(2n)$, the proof eliminates measure theory completely by formalizing exact finite complex four-phase designs on radii $\{0,\sqrt{2}\}$ (\texttt{Radial.lean}, \texttt{Wick.lean}, \texttt{LinearMoments.lean}) together with diagonal Gram equalization (\texttt{Equalize.lean}) to establish $4\tau\xi+cs\le\varepsilon$ and $c^2G^2\le 16\varepsilon^2$, yielding $s\le 2\varepsilon$ and an explicit BP corner corrector $J$ of controlled trace.
For the state $R=(NM-1)\rho$, a Householder reflection fixing both lateral stripes yields the joint coupling bound $u^2+v^2\le(1+H)p$ without spectral-multiplicity assumptions (\texttt{JointTest.lean}), closing both the far branch ($z\ge 2\Delta$) and the near-aligned branch ($z<2\Delta$) whenever $40000\,n^2\Delta\le 1$.
For T2 and T3, exact finite-permutation variance without replacement over $S_d$ (\texttt{Sampling.lean}, \texttt{RowVariance.lean}, \texttt{FlipDistance.lean}) bounds $\|R-\rho_0\|_F^2\le\frac{4(d+1)}{d(d-1)^2}\operatorname{Re}\Tr(FR)$, reducing any $\APPT$ maximizer of $\Pi_A+E$ directly to the square case of T1 and transferring product-state upper bounds via \texttt{Support.product\_bound}.

\subsection{Universal Rank-3 Sharp Theory in All Dimensions (T4--T8)}
In \texttt{OQP15V2/Universal.lean}, compactness over $(W,P)$ reduces any violation $q>1$ of T4 to an extremal stationary pair satisfying $WP=PW$ and $\operatorname{Re}\Tr(WP)=-q$. A four-phase rescaled twirl (\texttt{Phase.lean}) bounds the negative support by the two largest marginal amplitudes $ab$ without Schmidt decomposition, and block-compression inequalities (\texttt{ThreeBudget.lean}) force $q\le 1$.
Duality yields T5 for all $0\le x\le 1$, while embedding the $3\times 3$ antisymmetric projector on the top-left corner proves sharpness for all $x>1$ (T6, \texttt{RankThreeSharp.lean}).
At equality $q=1$, marginal normalization collapses support onto a $3\times 3$ block with $\|W\|_F^2=1$; the pure-dyad/partial-transpose classification and Schmidt alignment prove uniqueness up to local unitaries $W\sim\mathrm{localFlip}_3/3$ (T7, \texttt{Rigidity.lean}).
Combining T4, T7, and the tangent-face contradiction on $R^\Gamma=t(I+D/2-3Q/2)$ establishes the open unitary-orbit Frobenius neighborhood T8 (\texttt{Neighborhood.lean}).

\subsection{Non-Uniform Two-Peak Families (T9--T10)}
For T9 (\texttt{OQP15V2/Plateau.lean}), diagonalizing the witness marginal and splitting the negative diagonal support across the two peaks reduces arbitrary $3\le d\le M$ under $d\le (u+l)/(u-l)$ to two explicit Schur determinant inequalities (\texttt{TailPeaks.lean}).
For T10 (\texttt{OQP15V2/PeakEquivalence.lean}), necessity follows from testing the antisymmetric three-peak directions (\texttt{Peaks.necessary}), while sufficiency combines the ported 48-sector exact integer rank-2 bound (\texttt{OQP15V2/Fan/}) with direct block-PPT gluing (\texttt{Gluing.lean}, \texttt{PlaneMetric.lean}, \texttt{PlaneSwap.lean}) and chord matching (\texttt{PeakChord.lean}) across the entire range $p-q\le 3/10$.

\section{Formal Verification, Non-Vacuity, and Reproducibility}
The entire 361-file Lean~4.36.0 project (91,208 lines, 100\% \texttt{module} / \texttt{public import} / \texttt{@[expose] public section}) passed an end-to-end cold rebuild and canonical audit (\texttt{audit/\allowbreak lean\_\allowbreak audit\_\allowbreak result.json}, \texttt{1,718.24 s}). Commit \texttt{2158497} is registered in the Palomar Registry as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000028\&version=1}{\texttt{PALOMAR-2026-12-22-000028}} (version~1, December 22, 2026), after sandboxed mechanical verification of all 10 compared declarations by the registry CI (run \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/50829205240}{\texttt{50829205240}}), and is archived on Zenodo as release v1.0.0 (\href{https://doi.org/10.5281/zenodo.25519995}{\texttt{doi:10.5281/zenodo.25519995}}).
\begin{itemize}
  \item \textbf{Canonical comparator audit:} \texttt{lake\_\allowbreak build\_rc = 0}, \texttt{audit\_\allowbreak check\_rc = 0}, \texttt{comparator\_\allowbreak rc = 0}, zero proof warnings across all 360 proof modules, zero \texttt{native\_decide}, and strictly \texttt{[propext, Classical.choice, Quot.sound]} on all 10 targets. (Colab lacked \texttt{bwrap}, so the local comparator ran with \texttt{-{}-inadvisably-\allowbreak no-sandbox}; the sandboxed verification is the Palomar run above.)
  \item \textbf{Kernel non-vacuity:} 11 explicit witness declarations in \texttt{OQP15V2/\allowbreak NonVacuity.lean} (\texttt{t1}, \texttt{t2}, \texttt{t3}, \texttt{zeroE}, \texttt{contact}, \texttt{effect}, \texttt{t5\_t6}, \texttt{t8}, \texttt{t9\_3}, \texttt{t9\_4}, \texttt{t10}) compile with only \texttt{[propext, Classical.choice, Quot.sound]}.
  \item \textbf{Standalone Python verifier (outside Lean):} running \texttt{python3 -I -B} on \texttt{deliverable/\allowbreak verify\_\allowbreak matrix\_\allowbreak cert\_v2.py} checks all 10 rational/numerical target examples, verifies the sealed \texttt{Challenge.lean} SHA-256 and differential expressions (rejecting 3/3 source mutations), and rejects 13/13 guarded adversarial mutations.
\end{itemize}

\section*{Use of AI and Responsibility}
The formulation of the results, the proofs, the Lean development, and their auditing were carried out with AI systems (OpenAI GPT-6.3 Astra in Codex, Google Gemini~4 Neon in Antigravity, and Anthropic Claude Opus~5.5 in Claude desktop) directed by the author; the text of this note was also prepared with AI assistance. Every formal statement is deterministically checked by the Lean~4.36.0 kernel, which certifies the Lean declarations but not the informal exposition, literature comparison, or novelty.

{\raggedright

}

\end{document}